\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amssymb}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[Fences and orbits of linear extensions]{Fences do not maximise orbits of linear extensions}
\author{Vamshi Jandhyala}
\date{Preprint, version 3, 28 December 2026 (version 1: 23 October 2026). Not peer reviewed.}

\begin{document}

\begin{abstract}
For a finite poset $P$ let $f(P)=e(P)/\#\mathrm{Aut}(P)$ be the number of orbits of the automorphism group on the linear extensions, and let $g(n)$ be the largest value of $f$ over $n$-element posets. Stanley asked what can be said about $g(n)$ and whether the maximisers are disjoint unions of fences. We show that a disjoint union of fences attains $g(n)$ exactly when $n\le7$, $n=9$ or $n=13$. For $n\le11$ we find $g(n)$ and all maximisers by exhaustive computation; the first failure is an eight-element poset with $f=2384$ against $2100$ for the best fence union. For $n=13$ we find $g(13)=54{,}954{,}900$, attained only by the union of fences on $6$, $4$, $2$ and $1$ elements. The proof grows every connected poset with many linear extensions from a tree, one comparable pair at a time, which leaves a few thousand posets to examine. For $n=12$ and every $n\ge14$ we prove that no maximiser is a union of fences: for $n\le57$ by adding a seven- or eight-element component to an optimal fence union, and for larger $n$ by combining a construction posted by Graham with an upper bound for fence unions that follows from the chain-partition bound on linear extensions.
\end{abstract}

\maketitle

\noindent\emph{Status of this preprint.} Version 3, 28 December 2026: the case $n=13$, left open in versions 1 and 2, is settled (Theorem~\ref{thm:thirteen}, Section~\ref{sec:thirteen}). Version 2, 19 November 2026, after a review by Codex (OpenAI), extended Theorem~\ref{thm:large} from $n\ge58$ to $n=12$ and $n\ge14$. Version 1: 23 October 2026. Not peer reviewed.

\section{Introduction}

A linear extension of a finite poset $P$ is a way of listing its elements so that every relation $x<y$ puts $x$ before $y$. The automorphism group of $P$ permutes these listings, and only the identity fixes one, so every orbit has exactly $\#\mathrm{Aut}(P)$ elements. The number of orbits is therefore
\[
f(P)=\frac{e(P)}{\#\mathrm{Aut}(P)},
\]
where $e(P)$ is the number of linear extensions. Large $e(P)$ wants few relations, but few relations bring symmetry: the antichain has $e=n!$ and $f=1$. For the relation between the symmetry of a poset and its Ramsey degree in structural Ramsey theory, see Fouch\'e~\cite{Fo}. Stanley~\cite{MO} asked how large $f$ can be. Writing $g(n)$ for the maximum over $n$-element posets, what can be said about $g(n)$ and the posets attaining it, and in particular, are they disjoint unions of fences?

A \emph{fence} $Z_m$ is the poset $x_1<x_2>x_3<x_4>\cdots$ on $m$ elements; for odd $m\ge3$ its dual is a different poset, and we count both as fences. A linear extension of $Z_m$ gives positions $L(x_1)<L(x_2)>L(x_3)<\cdots$, which is an alternating permutation, so $e(Z_m)=E_m$, the Euler zigzag number~\cite{St}. Fences are a natural guess: they have many linear extensions for the number of relations, and little symmetry.

\emph{A first case.} For $n=5$ the maximiser is $Z_4+\bullet$, a four-element fence and a separate point: $e=5\cdot E_4=25$ and the automorphism group is trivial, so $f=25$. At $n=8$ this pattern breaks. The best union of fences is $Z_2+Z_4+2\bullet$, with $e=4200$ and two automorphisms (swap the points), so $f=2100$. The poset $Q+\bullet$ of Figure~\ref{fig:Q}, a six-element fence with one extra element below its middle peak, plus a point, has $e=8\cdot298=2384$ and no automorphisms.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,every node/.style={circle,fill,inner sep=1.6pt}]
  \node[label=below:$a$] (a) at (0,0) {}; \node[label=above:$b$] (b) at (1,1.2) {};
  \node[label=below:$c$] (c) at (2,0) {}; \node[label=above:$d$] (d) at (3,1.2) {};
  \node[label=below:$e$] (e) at (4,0) {}; \node[label=above:$f$] (f) at (5,1.2) {};
  \node[label=below:$g$] (g) at (3,-0.6) {};
  \draw (a)--(b)--(c)--(d)--(e)--(f); \draw (g)--(d);
  \node (p) at (6.3,0.6) {};
  \node[draw=none,fill=none] at (2.5,-1.6) {$Q+\bullet$: $f=2384$};
  \begin{scope}[xshift=8.6cm]
  \node (a2) at (0,0) {}; \node (b2) at (1,1.2) {};
  \node (c2) at (2,0) {}; \node (d2) at (3,1.2) {};
  \node (p1) at (4.2,0.6) {}; \node (p2) at (5,0.6) {};
  \node (u) at (5.9,0) {}; \node (v) at (5.9,1.2) {};
  \draw (a2)--(b2)--(c2)--(d2); \draw (u)--(v);
  \node[draw=none,fill=none] at (3,-1.6) {$Z_4+Z_2+2\bullet$: $f=2100$};
  \end{scope}
\end{tikzpicture}
\caption{Eight elements. Left: the maximiser $Q+\bullet$ (and its dual), not a union of fences, since $d$ is comparable with three elements. Right: the best union of fences. On seven elements the fence union $Z_4+Z_2+\bullet$ beats $Q$ ($f=525$ against $298$), but the best fence union on eight elements is this one with a second isolated point, and the swap of the two points halves $8\cdot525$ to $2100$; adding a point to $Q$ keeps the symmetry trivial, giving $8\cdot298=2384$.}
\label{fig:Q}
\end{figure}

\begin{theorem}\label{thm:small}
For $n\le11$ the values of $g(n)$ are
\[
1,\ 1,\ 3,\ 6,\ 25,\ 75,\ 525,\ 2384,\ 15372,\ 107280,\ 798435 .
\]
A disjoint union of fences attains $g(n)$ exactly when $n\le7$ or $n=9$. The maximisers for $n=8,10,11$ are $Q+\bullet$, $Q+Z_2+\bullet$ and $R+Z_2+\bullet$ (with the duals of the first two), where $R$ is $Q$ with one more element above $c$.
\end{theorem}

Theorem~\ref{thm:small} is a finite computation (Section~\ref{sec:comp}); its table, maximisers and method first appeared in the author's MathOverflow answer~\cite{Ans}, posted on 18 October 2026 and not edited since (checked 28 December 2026). The other two results settle the fence question for every $n\ge12$.

\begin{theorem}\label{thm:large}
For $n=12$ and for every $n\ge14$, no poset attaining $g(n)$ is a disjoint union of fences.
\end{theorem}

\begin{theorem}\label{thm:thirteen}
$g(13)=54{,}954{,}900$, and the only poset attaining it is $Z_6+Z_4+Z_2+\bullet$.
\end{theorem}

So a union of fences attains $g(n)$ exactly when $n\le7$, $n=9$ or $n=13$. Theorem~\ref{thm:thirteen} is computer-assisted; Section~\ref{sec:thirteen} gives the argument that reduces it to a short enumeration.

Two competitors are used for Theorem~\ref{thm:large}. For $n=12$ and $14\le n\le57$ it is the poset $Q$ of Figure~\ref{fig:Q}, or $R$, beside an optimal fence union on the remaining points, compared exactly with the best fence union (Lemma~\ref{lem:sum}). For larger $n$ it is Graham's answer~\cite{Gr} to Stanley's question: a few maximal elements over many minimal ones, wired so that the only symmetry permutes the top. Graham estimated that this beats tree-like posets for large $n$. Proposition~\ref{prop:fence}, a consequence of the chain-partition bound, makes the comparison with fences explicit; for $58\le n\le180$ it is completed by an exact computation of the best fence union.

\section{An upper bound for unions of fences}

The bound rests on one counting fact.

\begin{lemma}\label{lem:pairs}
If $P$ has $n$ elements and contains $t$ pairwise disjoint pairs $a_i<b_i$, then $e(P)\le n!/2^t$.
\end{lemma}

This is the case of two-element chains of the standard chain-partition bound $e(P)\le n!/\prod_i|C_i|!$ for a partition of $P$ into chains $C_i$ (see Pak~\cite[\S4.2]{Pak} and Bochkov and Petrov~\cite{BP}); the short proof is included for completeness.

\begin{proof}
Order the elements uniformly at random. For disjoint pairs the events ``$a_i$ comes before $b_i$'' are independent, each of probability $\tfrac12$, so all $t$ hold for exactly $n!/2^t$ orderings. Every linear extension is one of them.
\end{proof}

In words: each disjoint relation at least halves the number of admissible orderings. A fence $Z_m$ contains the $\lfloor m/2\rfloor$ disjoint pairs $x_1<x_2$, $x_3<x_4$, \dots, and $\lfloor m/2\rfloor\ge m/3$ when $m\ge2$.

\begin{proposition}\label{prop:fence}
Let $P$ be a disjoint union of fences on $n$ elements, $k$ of which are isolated points. Then
\[
f(P)\le\frac{n!}{2^{(n-k)/3}\,k!} .
\]
\end{proposition}

\begin{proof}
The non-singleton fences cover $n-k$ elements and contain at least $(n-k)/3$ disjoint comparable pairs, so $e(P)\le n!/2^{(n-k)/3}$ by Lemma~\ref{lem:pairs}. Any permutation of the $k$ isolated points is an automorphism, so $\#\mathrm{Aut}(P)\ge k!$.
\end{proof}

The bound reads: a union of fences loses a factor $2^{1/3}$ per element in a fence, and a factor $k!$ for its isolated points. Whatever $k$ is, the combined loss is at least $2^{(n-1)/3}$, exponential in $n$ (Section~4). The construction below loses only a factor $n^{\log_2n+1}$, which grows more slowly than any exponential.

For the exact comparison in the middle range we also need the exact value. The components of a fence union are fences $Z_m$ and, for odd $m\ge3$, their duals $Z_m^*$. One has $\#\mathrm{Aut}(Z_m)=2$ for odd $m\ge3$ (the reflection $x_i\mapsto x_{m+1-i}$) and $1$ otherwise, since an automorphism of a path is the identity or the reflection, and for even $m$ the reflection reverses the relations. For a union with $c$ copies of a component $C$ of size $m$, the standard shuffle and wreath-product counts give
\begin{equation}\label{eq:exact}
f(P)=n!\prod_{C}\frac{1}{c_C!}\Bigl(\frac{E_m}{m!\,\#\mathrm{Aut}(C)}\Bigr)^{c_C}.
\end{equation}
Each component contributes its share $E_m/m!$ of orderings, divided by its own symmetry, and $c$ identical components contribute a further $c!$ for permuting them. Maximising~\eqref{eq:exact} over multisets of components is a knapsack over $n$, computed exactly in rational arithmetic.

\begin{lemma}\label{lem:sum}
Let $A$ and $B$ be posets on $a$ and $b$ elements such that no connected component of $A$ is isomorphic to a connected component of $B$. Then $f(A+B)=\binom{a+b}{a}f(A)f(B)$.
\end{lemma}

\begin{proof}
A linear extension of $A+B$ is a shuffle of one of $A$ and one of $B$, so $e(A+B)=\binom{a+b}{a}e(A)e(B)$. An automorphism permutes the connected components and maps each to an isomorphic one, so it maps $A$ to $A$ and $B$ to $B$, and $\#\mathrm{Aut}(A+B)=\#\mathrm{Aut}(A)\,\#\mathrm{Aut}(B)$.
\end{proof}

The posets $Q$ and $R$ are connected and are not fences (the element $d$ is comparable with three others), and both have trivial automorphism group with $e(Q)=298$ and $e(R)=1613$. So for any fence union $U$ on $n-7$ or $n-8$ points,
\begin{equation}\label{eq:QR}
f(Q+U)=\binom n7\,298\,f(U),\qquad f(R+U)=\binom n8\,1613\,f(U).
\end{equation}

\section{Graham's construction}

\begin{lemma}[Graham~\cite{Gr}]\label{lem:graham}
Let $j\ge1$ and $1\le m\le2^j-1$. There is a poset on $n=j+m$ elements with $f\ge m!$.
\end{lemma}

\begin{proof}
Take $j$ top elements $A$ and $m$ bottom elements $b_S$, one for each set $S$ in a family of $m$ distinct nonempty subsets of $A$ that contains $A$ itself, with $b_S<a$ exactly when $a\in S$. Listing all bottoms first, in any order, and then all tops, in any order, gives $m!\,j!$ linear extensions. Each bottom lies below some top and each top lies above $b_A$, so bottoms are exactly the minimal elements that are not maximal, and every automorphism maps tops to tops. An automorphism is determined by its action on $A$, because $b_S$ is the only bottom whose up-set is $S$. So $\#\mathrm{Aut}\le j!$ and $f\ge m!$.
\end{proof}

What pins down the tops is that $A$ itself is one of the sets: every top then lies above $b_A$. The empty set could be allowed too (an isolated bottom $b_\emptyset$ is still minimal and still the only bottom with its up-set, and the Lean proof does without the nonempty condition), but nothing is gained for Theorem~\ref{thm:large}. Figure~\ref{fig:graham} shows a small case.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,every node/.style={circle,fill,inner sep=1.6pt}]
  \foreach \i/\x in {1/1.5,2/4,3/6.5} { \node[label=above:$a_\i$] (a\i) at (\x,2) {}; }
  \foreach \k/\S/\x in {1/{1}/0,2/{2}/1.33,3/{3}/2.67,4/{12}/4,5/{13}/5.33,6/{23}/6.67,7/{123}/8} { \node[label=below:{\scriptsize $b_{\S}$}] (b\k) at (\x,0) {}; }
  \draw (b1)--(a1); \draw (b2)--(a2); \draw (b3)--(a3);
  \draw (b4)--(a1); \draw (b4)--(a2); \draw (b5)--(a1); \draw (b5)--(a3);
  \draw (b6)--(a2); \draw (b6)--(a3); \draw (b7)--(a1); \draw (b7)--(a2); \draw (b7)--(a3);
\end{tikzpicture}
\caption{Graham's construction with $j=3$ tops and all $m=7$ nonempty subsets as bottoms ($n=10$). Any order of the seven bottoms followed by any order of the three tops is a linear extension, so $e\ge7!\,3!$, while the only symmetries permute the tops, so $\#\mathrm{Aut}\le3!$ and $f\ge7!=5040$. For larger $n$ the bottoms outnumber the tops exponentially, and $f$ is within a factor $n^{\log_2n+1}$ of $n!$.}
\label{fig:graham}
\end{figure}

For given $n$ let $J(n)$ be the least $j$ with $2^j+j-1\ge n$; then $g(n)\ge(n-J(n))!$. Since $J(n)\le\log_2n+1$, this is $n!$ divided by a factor at most $n^{\log_2n+1}$.

\section{Proof of Theorem~\ref{thm:large}}

\emph{Small range.} Write $F(n)$ for the largest value of~\eqref{eq:exact} over fence unions on $n$ points. For $n=12$ and $14\le n\le57$ we computed $F$ exactly and found
\[
\max\Bigl(\tbinom n7\,298\,F(n-7),\ \tbinom n8\,1613\,F(n-8)\Bigr)>F(n),
\]
so by~\eqref{eq:QR} some poset that is not a fence union beats every fence union. At $n=12$, for example, $f(Q+Z_4+\bullet)=\binom{12}7\cdot298\cdot25=5{,}900{,}400$ while $F(12)=4{,}227{,}300$. The inequality also holds at $n=8,10,11$ and fails at $n=9$ and $n=13$, by the same factor $0.944$; at both of these a union of fences is in fact the maximiser.

For $n\ge58$ fix a union of fences $P$ with $k$ isolated points and put $j=J(n)$. It is enough to show $f(P)<(n-j)!$.

\emph{Large $n$.} By Proposition~\ref{prop:fence} it suffices that $k!\,2^{(n-k)/3}>n!/(n-j)!$ for every $k$. The left side is smallest at $k\in\{0,1\}$, where it is at least $2^{(n-1)/3}$, because each further step multiplies it by $(k+1)\,2^{-1/3}\ge1$. So it suffices that
\begin{equation}\label{eq:cube}
\Bigl(\frac{n!}{(n-j)!}\Bigr)^3<2^{\,n-1}.
\end{equation}
The left side is at most $n^{3j}\le n^{3(\log_2n+1)}$, and $(n-1)/3>(\log_2n+1)\log_2n$ holds at $n=200$ and its difference grows with $n$, so~\eqref{eq:cube} holds for all $n\ge200$. Checking~\eqref{eq:cube} exactly with integers shows it holds for every $181\le n\le199$ as well (and fails at $n=180$).

\emph{Middle range.} For $58\le n\le180$ we compare $F(n)$ with $(n-J(n))!$; the construction wins at every $n$ in this range. (For $12\le n\le57$ it loses, which is why the small range uses $Q$ and $R$.) \qed

\section{The computation behind Theorem~\ref{thm:small}}\label{sec:comp}

Every poset on at most $11$ elements was generated by nauty's \texttt{genposetg}~\cite{McK} ($46{,}749{,}427$ posets at $n=11$; the counts for $n\le11$ match OEIS A000112). For each, $e(P)$ was computed by dynamic programming over down-sets and $\#\mathrm{Aut}(P)$ by backtracking over the Hasse diagram. Integrality of $e(P)/\#\mathrm{Aut}(P)$ was asserted for every poset, as the free action requires. For $n\le8$ the whole search was repeated independently in Sage, with the same maxima and maximisers. The best fence unions for $n\le11$, from~\eqref{eq:exact}, agree with $g(n)$ exactly when $n\le7$ or $n=9$, and are $2100$, $76860$ and $704550$ for $n=8,10,11$.

\begin{remark}
The sequence $g(n)$ is not in the OEIS (searched 28 December 2026). Lemma~\ref{lem:graham} and the bound $f(P)\le e(P)\le n!$ give $n!/n^{\log_2n+1}\le g(n)\le n!$.
\end{remark}

\section{Thirteen elements}\label{sec:thirteen}

There are too many posets on $13$ elements to list. Two observations make the case small. A disconnected poset is controlled by its components, which have at most $12$ elements. And a connected poset matters only if it has many linear extensions, while $f\le e$; such posets can be reached from trees without ever passing through a poset with few linear extensions.

Write $T=54{,}954{,}900$. The components of $Z_6+Z_4+Z_2+\bullet$ are pairwise non-isomorphic with trivial automorphism groups, so by~\eqref{eq:exact}
\[
f(Z_6+Z_4+Z_2+\bullet)=\frac{13!}{6!\,4!\,2!\,1!}\cdot61\cdot5\cdot1\cdot1=T .
\]

\subsection*{Connected posets}
We compare orders on a fixed set: $Q\subseteq P$ means that every relation of $Q$ holds in $P$. Then every linear extension of $P$ is one of $Q$, so $e(P)\le e(Q)$. A \emph{tree order} is the order generated by an orientation of the edges of a tree.

\begin{lemma}\label{lem:grow}
Let $P$ be a connected poset with $e(P)\ge t$. There are orders $Q_0\subset Q_1\subset\dots\subset Q_r=P$ on the same set such that $Q_0$ is a tree order, each $Q_{i+1}$ has exactly one more comparable pair than $Q_i$, and $e(Q_i)\ge t$ for every $i$.
\end{lemma}

\begin{proof}
Join two elements by an edge when they are comparable in $P$. This graph is connected; take a spanning tree, orient each edge as in $P$, and let $Q_0$ be the order it generates. Then $Q_0\subseteq P$.

Now let $Q\subsetneq P$ be any order. Among the elements $x$ for which some $y$ has $x<_Py$ but not $x<_Qy$, choose one that is minimal in $Q$; among the corresponding $y$, choose one that is maximal in $Q$. We claim that $Q$ together with the single pair $x<y$ is again an order. If $z<_Qx$, then $z<_Py$, so $z<_Qy$ by the choice of $x$. If $y<_Qz$, then $x<_Pz$, so $x<_Qz$ by the choice of $y$. Hence the new relation is transitive, and it is antisymmetric because it lies in $P$. Repeating this step reaches $P$. All the orders lie inside $P$, so each has $e(Q_i)\ge e(P)\ge t$.
\end{proof}

So the connected posets with $e\ge t$ can be listed: start with the tree orders with $e\ge t$, add one comparable pair in every way that gives an order, discard the results with $e<t$, and repeat until nothing new appears. We ran this for $13$ elements with $t=T$ and for $12$ elements with $t=T/13=4{,}227{,}300$. Up to isomorphism the outcome is as follows.

\begin{center}
\begin{tabular}{ccccc}
\toprule
elements & $t$ & tree orders & connected posets with $e\ge t$ & largest $f$ among them\\
\midrule
12 & $4{,}227{,}300$ & $1144$ & $4867$ & $2{,}166{,}480$\\
13 & $54{,}954{,}900$ & $781$ & $2604$ & $2{,}395{,}350$\\
\bottomrule
\end{tabular}
\end{center}

A connected poset outside the list has $f\le e<t$, and one inside it has $f<t$ by the last column. So every connected poset has $f<T/13$ on $12$ elements and $f<T$ on $13$ elements. On $13$ elements the margin is wide: each of the $2604$ posets has at least $23$ automorphisms, since otherwise its $f$ would be at least $T/22>2{,}395{,}350$.

\subsection*{Sums}
Let $P$ have $13$ elements and components $C_1,\dots,C_s$ of sizes $k_1,\dots,k_s$. Linear extensions of $P$ are shuffles of linear extensions of the components, and an automorphism permutes isomorphic components and acts within them, so
\begin{equation}\label{eq:sum}
f(P)=13!\,\prod_{i=1}^{s}\frac{f(C_i)}{k_i!}\cdot\prod_{C}\frac1{m_C!},
\end{equation}
where $C$ runs over the isomorphism types of components and $m_C$ is the number of copies. The exhaustive lists behind Theorem~\ref{thm:small} give the largest $f$ over connected posets on $k\le11$ elements:

\begin{center}
\begin{tabular}{c*{11}{r}}
\toprule
$k$ & 1&2&3&4&5&6&7&8&9&10&11\\
\midrule
largest $f$ & 1&1&1&5&11&61&298&1613&9348&61658&465590\\
\bottomrule
\end{tabular}
\end{center}

For $k=4$ and $k=6$ the maximum is attained only by the fence, and every other connected poset has $f\le3$ and $f\le57$ respectively. For $k\le2$ there is only one connected poset.

\begin{proof}[Proof of Theorem~\ref{thm:thirteen}]
Bound each factor $f(C_i)$ in~\eqref{eq:sum} by the values above, separating the fences $Z_6$ and $Z_4$ from the other components of their sizes, and keep the factor $1/m!$ only for repeated copies of $Z_6$, $Z_4$, $Z_2$ and $\bullet$. This leaves one number for each way of writing $13$ as a sum of component sizes. For sizes $6,4,2,1$ with both larger components fences it is $T$, and in every other case it is less than $T$, by a finite check in exact arithmetic. The symmetry factor is needed: three components with $f=5$ on four elements and a point would give $56{,}306{,}250>T$, but only one poset has $f=5$, so three copies of it lose a further factor $3!$.
\end{proof}

The margin is small. Among sums whose components all have at most $11$ elements, the second largest value is $52{,}902{,}564$, from a ten-element component with $f=61658$ beside $Z_2+\bullet$.

\section{Verification}\label{sec:verify}

\emph{Programs.} The accompanying repository contains the search programs for $n\le11$ with the Sage cross-check; an exact computation of the best fence union for every $n\le200$, and of the comparison with $Q$ and $R$ for $n\le57$, with two independent programs that share no code; brute-force checks of $e(Z_m)=E_m$ and of $\#\mathrm{Aut}(Z_m)$ for $m\le8$; and an exact check of~\eqref{eq:cube}. The lists of Section~\ref{sec:thirteen} were produced by two programs that share no code (one in C++ with nauty, one in Python without it); they agree on the number of tree orders, the number of posets and the largest $f$ for $12$ and $13$ elements. The first also reproduces the counts of connected posets with $e\ge t$ obtained from the exhaustive lists on $8$, $9$ and $10$ elements for five thresholds.

\emph{Lean.} In Lean~4 with Mathlib are formalised: the free action and $f=e/\#\mathrm{Aut}$; the posets $Q$, $Q+\bullet$, $R$ and their counts; Lemma~\ref{lem:pairs}, Proposition~\ref{prop:fence}, Lemma~\ref{lem:graham}, and Theorem~\ref{thm:large} for $n\ge181$. For Theorem~\ref{thm:thirteen} the whole argument is formalised except the enumerations: the value $f(Z_6+Z_4+Z_2+\bullet)=T$, Lemma~\ref{lem:grow}, the bound that~\eqref{eq:sum} gives, the decomposition into components, and the finite check. The formal theorem has as its hypothesis exactly the two enumerations at $12$ and $13$ elements and the largest values of $f$ for connected posets on $3$ to $11$ elements, with the statements about $4$ and $6$ elements above; its conclusion is Theorem~\ref{thm:thirteen}, including uniqueness. The enumerations themselves, Lemma~\ref{lem:sum} as stated, Theorem~\ref{thm:small} and the ranges $12\le n\le57$ and $58\le n\le180$ of Theorem~\ref{thm:large} are not formalised.

{\raggedright\hspace*{\parindent}\emph{Archive.} The programs and the Lean project are in the folder \texttt{fences-orbit-maximisers} of the repository \url{https://github.com/jvvk/mathematics} (this version: tag \texttt{fences-orbit-maximisers-v3}). All versions are archived on Zenodo, \href{https://doi.org/10.5281/zenodo.24365602}{doi:10.5281/zenodo.24365602}.\par}

\emph{Acknowledgement.} The question is due to Richard Stanley and the construction of Lemma~\ref{lem:graham} to Graham's MathOverflow answer. The computations, the proofs and this note were developed with Claude (Anthropic), which also wrote the Lean formalisation.

\end{document}